\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\ifdefined\pdfmapfile
 \pdfmapfile{+lm.map}
 \pdfmapfile{+symbols.map}
\fi
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{booktabs,longtable,array}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{fancyhdr}
\hypersetup{colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,
 urlcolor=blue!40!black,
 pdftitle={Hartree-Fock Kinetic Energy Can Exceed the Exact Value for Three Clamped Coulomb Nuclei},
 pdfauthor={Xiuzhi Yang}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title{Hartree--Fock Kinetic Energy Can Exceed the Exact Value\\
for Three Clamped Coulomb Nuclei}
\author{Xiuzhi Yang}
\date{1 December 2026}

\begin{document}
\maketitle
\begin{abstract}
We construct a two-electron continuum counterexample to the inequality
that the Hartree--Fock kinetic energy is no larger than its exact ground-state
counterpart. The external potential is generated by three clamped point
nuclei of positive integer charge. The exact ground state is unique, and
minimization over all complex spinor Slater determinants yields a unique
closed-shell occupied projector that preserves spin and spatial symmetries.
The construction tunes an atomic well and a distant diatomic cluster close
to a one-electron level crossing. The resulting small excitation gap
enhances the second-order correlation coefficient. Comparing this
coefficient at two finite geometries and applying the molecular scaling
identity produces a strict kinetic-energy reversal. A final dilation
restores unit electron--electron coupling with nuclear charges
\(3M,2M,2M\). The absolute kinetic-energy excess can be arbitrarily large
over this family when nuclear charges are not bounded above.
\end{abstract}


\paragraph{Scope.}
This is an existence theorem. The construction specifies a countable
family of clamped geometries but does not certify a particular numerical
parameter tuple. The model is nonrelativistic and permits unbounded
nuclear charges. No claim is made about equilibrium geometries, neutral
molecules, or laboratory applicability. The proof does not use a
finite orbital basis and is independent of the earlier confining-potential
construction.

\paragraph{Disclosure.}
ChatGPT assisted with the derivations. This manuscript has not been
peer reviewed.

\setcounter{tocdepth}{1}
\begingroup\small\setlength{\parskip}{0pt}\tableofcontents\endgroup
\newpage

\section{Statement and the explicit nuclear family}
\label{sec:statement}

Let
\begin{equation}
 H[v]=-\frac12(\Delta_1+\Delta_2)+v(x_1)+v(x_2)
       +\frac1{|x_1-x_2|}
 \label{eq:physicalH}
\end{equation}
act on
\(\bigwedge^2 L^2(\mathbb R^3;\mathbb C^2)\).
The exact energy is the minimum over all normalized antisymmetric states.
The HF energy is the minimum over \emph{all} normalized single Slater
determinants of general complex spin orbitals. A unique HF state below
means uniqueness of its occupied rank-two projector, equivalently of its
Slater state up to a phase.

For \(L,M\in\mathbb N\) and \(d>0\), fix orthogonal unit vectors
\(e_1,e_2\) and define
\begin{align}
 V_{M,L,d}(y)
 &=-\frac{3M}{|y|}
   -\frac{2M}{|y-(d/M)(Le_1+e_2/2)|}
   -\frac{2M}{|y-(d/M)(Le_1-e_2/2)|}.
 \label{eq:family}
\end{align}
These are precisely three positive point-nucleus Coulomb attractions.
All three nuclear positions are distinct for \(L\geq1\) and \(d>0\).
For rational \(d\), the positions are rational in the fixed coordinate
basis. There is no additional trap, external field, signed charge density,
or oscillating correction.

\begin{theorem}[Three positive integer nuclei]
\label{thm:main}
For every \(\mathcal K>0\), there are finite \(L,M\in\mathbb N\) and
\(d\in\mathbb Q_{>0}\) such that \(H[V_{M,L,d}]\) has a unique exact
ground state and a unique global HF minimizing projector, with
\begin{equation}
 T_{\mathrm{HF}}-T_{\mathrm E}>\mathcal K.
 \label{eq:reversal}
\end{equation}
The HF projector has the closed-shell form
\(p\otimes I_2\), where \(p\) has rank one and admits a real positive
spatial orbital. It is invariant under every one-particle spatial symmetry
of the Hamiltonian. Thus there is no spontaneous spin or spatial symmetry
breaking in the HF minimizer.
\end{theorem}

In particular, the universal inequality \(T_{\mathrm{HF}}\leq T_{\mathrm E}\)
fails in this nuclear-Coulomb class. The arbitrary size of \(\mathcal K\)
is an absolute-energy statement over a family with unbounded charges; it
does not assert a large relative error or a realistic chemical effect.

The conjecture, its continuum and Coulomb-interaction scope, and the exclusion
of spontaneous symmetry breaking are discussed in \cite{CLB}. That paper
also identifies nuclear Coulomb attractions as the subclass of greatest
practical interest. Its molecular virial relation is used here in an
equivalent homothetic form. The atomic weak-coupling uniqueness results in
\cite{GH} provide related context; the multicenter global HF lemma needed
here is proved directly, without importing an atomic charge threshold.

\paragraph{Proof structure.}
We first prove global HF uniqueness at sufficiently weak interaction for an
arbitrary fixed gapped nuclear one-body Hamiltonian. The exact and HF
second-order expansions then yield a positive double-excitation
resolvent expression. Next, a three-nucleus cluster construction makes
this coefficient unbounded near population balance and bounded at a
fixed later geometry. Finally, a strict inequality at just two finite
geometries is transferred to the actual correlation gap. The mean value
theorem and molecular scaling give the kinetic reversal. Coordinate
dilation restores unit electron--electron coupling.

\section{Weak coupling: full global Hartree--Fock and the double-excitation coefficient}
\label{sec:nuclear-hf}

Throughout this section $h=-\frac12\Delta+v$ on $L^2(\mathbb R^3)$, where
$v$ is a finite sum of attractive point-Coulomb potentials. Suppose its
lowest eigenvalue $e_0<0$ is simple, with real normalized eigenfunction
$\phi_0>0$, and
\[
 g=\inf\bigl(\sigma(h)\setminus\{e_0\}\bigr)-e_0>0.
\]
The form domain is $H^1$, and $D(h)=H^2$. Put $p_0=|\phi_0\rangle
\langle\phi_0|$, $q_0=1-p_0$, and let spin identities be implicit when
appropriate. The interaction is $W=|x_1-x_2|^{-1}$.

\begin{lemma}[Full global HF at sufficiently weak coupling]
\label{lem:nuclear-full-hf}
There exists $\lambda_0>0$ such that, for $0\leq\lambda<\lambda_0$,
the functional
\[
 \mathcal E_\lambda(P)=\operatorname{Tr}(hP)+\lambda\mathcal W(P)
\]
on all rank-two complex spinor projectors with finite kinetic energy has
a unique global minimizing projector. It is of the form
$P_\lambda=p_\lambda\otimes I_2$, with $\operatorname{rank}p_\lambda=1$,
and it depends real-analytically on $\lambda$ locally in the $H^1$ graph
chart described below. Its spatial orbital can be chosen strictly positive
and real. Every spatial symmetry of the Hamiltonian is preserved.
The same conclusion holds with a common $\lambda_0$ over a compact family
having a common positive one-body gap, uniform lower energy bounds, and
uniform Coulomb form bounds. Compact resolvent is not assumed.
\end{lemma}

\begin{proof}
Let $P_0=p_0\otimes I_2$, $Q_0=1-P_0$, and $A=h-e_0$. On
$Q_0H^1(\mathbb R^3;\mathbb C^2)$ the norm
$\|u\|_B^2=\langle u,Au\rangle$ is equivalent to the $H^1$ norm.
Indeed, $A\geq g$ on this subspace, while the Coulomb potential is
infinitesimally form-bounded with respect to $-\Delta$. All equivalence
constants can be uniform under the conditions in the statement.

Write $J_0=D(|\phi_0|^2,|\phi_0|^2)$, where
$D(f,k)=\iint f(x)k(y)|x-y|^{-1}\,dx\,dy$.
Since $\mathcal W(P)\geq0$ for every Slater determinant, every state with
$\mathcal E_\lambda(P)\leq 2e_0+\lambda J_0$ obeys
\[
 L(P):=\operatorname{Tr}(AP)\leq\lambda J_0,
 \qquad \tau(P):=\operatorname{Tr}(Q_0P)\leq\frac{\lambda J_0}{g}.
\]
If $\tau(P)<1$, the occupied subspace is the graph of a unique map
$X:\mathbb C^2\longrightarrow Q_0H^1$. Let $\Phi_0$ be the ground
spin-doublet frame. Its canonical orthonormal frame is
\[
 U(X)=(\Phi_0+X)(I+X^*X)^{-1/2}.
\]
With $\|X\|_B^2=\operatorname{Tr}(X^*AX)$, elementary principal-angle
identities give
\[
 L(P)=\operatorname{Tr}\bigl[X^*AX(I+X^*X)^{-1}\bigr],\qquad
 \|X\|_B^2\leq\frac{L(P)}{1-\tau(P)}.
\]
Thus every state at or below the trial energy lies in one arbitrarily
small fixed $B$-ball when $\lambda$ is sufficiently small.

In this chart, subtract $2e_0$ and write
\[
 F_\lambda(X)=F_0(X)+\lambda\mathcal W(U(X)),\qquad
 F_0(X)=\operatorname{Tr}\bigl[X^*AX(I+X^*X)^{-1}\bigr].
\]
These are real-analytic functions of the underlying real Hilbert space.
The continuous four-slot Coulomb estimate
\[
 |\mathcal D(a,b;c,d)|\leq C
 \|a\|_{H^1}\|b\|_{H^1}\|c\|_{H^1}\|d\|_{H^1}
\]
follows from the translated Hardy inequality, or from HLS and Sobolev
embedding. The finite-dimensional inverse square root and its first two
derivatives are bounded on a fixed small graph ball. Consequently,
for sufficiently small $r>0$,
\[
 D^2F_0(X)[Y,Y]\geq \|Y\|_B^2,\qquad
 |D^2\mathcal W(U(X))[Y,Y]|\leq M_r\|Y\|_B^2
 \quad (\|X\|_B\leq r).
\]
The first inequality also follows directly from
$D^2F_0(0)[Y,Y]=2\|Y\|_B^2$ and operator-norm continuity of the
Hessian. For $\lambda M_r<1/2$, $F_\lambda$ is strongly convex on
this convex ball.

The analytic implicit-function theorem at $(X,\lambda)=(0,0)$ gives
a stationary branch $X_\lambda$ inside the ball, since the Hessian there
is the isomorphism $2I$ in the $B$ scalar product. Strong convexity gives
$F_\lambda(X_\lambda)\leq F_\lambda(0)=\lambda J_0$ and makes
$X_\lambda$ the unique minimum within the ball. Every other Slater with
energy at most the trial energy is in the same ball; every Slater above
the trial energy has larger energy. Therefore this stationary branch is
the unique full global HF minimum. This argument proves existence
without weak compactness or a compact one-body resolvent.

For the uniform-family assertion one can also minimize the strongly
convex continuous function on a common closed $B$-ball. It is weakly
lower semicontinuous, and the ball is weakly compact. Its boundary lies
above $F_\lambda(0)$ for small $\lambda$, because $F_0$ has a uniform
positive quadratic lower bound and $\mathcal W\geq0$. Its minimum is
therefore interior. This supplies a common small-coupling threshold.
If the parameter family is real analytic after a unitary identification
on a common form domain, the local implicit-function theorem also gives
analyticity in that parameter. Uniform bounds alone are not being used
to assert parameter analyticity.

The energy is invariant under every constant spin rotation. Uniqueness
forces $P_\lambda$ to commute with $I\otimes SU(2)$, hence
$P_\lambda=p_\lambda\otimes I_2$. Complex conjugation and replacement
of the spatial orbital by its modulus show that the orbital can be
chosen real and nonnegative. The Hartree Euler equation and positivity
improvement make it strictly positive. Any one-particle spatial symmetry
preserving $h$ and $W$ similarly leaves the unique projector invariant.
\end{proof}

\begin{lemma}[Correlation coefficient at order two]
\label{lem:nuclear-c2}
Let $E_\lambda$ be the exact two-electron ground-state energy and
$E_{\mathrm{HF},\lambda}$ the full global HF minimum. Then
\[
 C_\lambda:=E_{\mathrm{HF},\lambda}-E_\lambda
       =\lambda^2 c_2+O(\lambda^3),
\]
where, on the symmetric spatial two-particle space,
\[
 c_2=\left\langle Q_2W(\phi_0\otimes\phi_0),
 (h_1+h_2-2e_0)^{-1}
 Q_2W(\phi_0\otimes\phi_0)\right\rangle,\qquad
 Q_2=q_0\otimes q_0.
\]
In particular, if $\phi_1$ is any real normalized excited bound
eigenfunction with energy $e_1>e_0$, then
\[
 c_2\geq
 \frac{D(\phi_0\phi_1,\phi_0\phi_1)^2}{2(e_1-e_0)}.
\]
Also
\[
 0\leq c_2\leq\frac{\|W(\phi_0\otimes\phi_0)\|_2^2}{2g}.
\]
\end{lemma}

\begin{proof}
The spatial free ground state is $\psi_0=\phi_0\otimes\phi_0$;
it is simple and separated from the remainder of the spectrum by at
least $g$. Since $W\geq0$, the min--max principle puts the next spectral
level of $H_\lambda$ at or above $2e_0+g$, whereas the product trial
state gives $E_\lambda\leq 2e_0+\lambda J_0$. Thus
$\lambda J_0<g/2$ guarantees an isolated ground eigenvalue with a
gap of at least $g/2$. In a compact family the same argument applies
with a common gap lower bound and a common upper bound for $J_0$.
In particular, the analytic branch used below is the actual ground
state throughout the chosen weak-coupling interval.
Coulomb multiplication is infinitesimally operator-bounded with respect
to the kinetic operator. Analytic perturbation theory on the fixed
$H^2(\mathbb R^6)$ domain therefore gives the exact energy expansion.
The spin-singlet lift is the fermionic ground state for small $\lambda$;
it is also the positive spatial ground state.

Let $J(x)=\int |\phi_0(y)|^2|x-y|^{-1}\,dy$,
$b=q_0(J\phi_0)$, and
$R=q_0(h-e_0)^{-1}q_0$. The HF spatial orbital has expansion
\[
 \phi_\lambda=\phi_0-\lambda Rb+O_{H^1}(\lambda^2).
\]
This follows by differentiating its normalized Hartree equation.
Expanding $2\langle\phi,h\phi\rangle+\lambda D(\phi^2,\phi^2)$
gives
\[
 E_{\mathrm{HF},\lambda}
 =2e_0+\lambda J_0-2\lambda^2\langle b,Rb\rangle
   +O(\lambda^3).
\]
The exact second-order term is the negative reduced-resolvent quadratic
form of $W\psi_0$. The single-excitation component equals
$b\otimes\phi_0+\phi_0\otimes b$, and contributes
$2\langle b,Rb\rangle$. The remaining component is $Q_2W\psi_0$.
The free operator preserves these mutually orthogonal sectors, so
subtracting the expansions gives the stated expression for $c_2$.
Hardy's inequality shows $W\psi_0\in L^2$.

On the double-excitation sector the free excitation operator is at least
$2g$. Its component on $\phi_1\otimes\phi_1$ has denominator
$2(e_1-e_0)$ and matrix element
$D(\phi_0\phi_1,\phi_0\phi_1)$, giving both bounds.
\end{proof}

\section{Homothetic nuclear scaling and the kinetic-energy sign}
\label{sec:nuclear-scaling}

Fix positive charges $z_A$ and distinct reference positions $\rho_A$.
Let
\[
 v_t(x)=-\sum_A\frac{z_A}{|x-t\rho_A|},\qquad
 H_\lambda(t)=T+\sum_{i=1}^2v_t(x_i)+\lambda W,
\]
and set $C_\lambda(t)=E_{\mathrm{HF},\lambda}(t)-E_\lambda(t)$.
On a compact interval of $t>0$, suppose the one-body ground state has
a positive uniform spectral gap. Choose $\lambda>0$ small enough for
the preceding full-global-HF lemma uniformly on this interval.

All nuclear singularities can be fixed before differentiating. The
unitary dilation $x_i=t y_i$ gives
\[
 H_\lambda(t)\simeq t^{-2}\bigl[T+tV_1+t\lambda W\bigr].
\]
The bracketed operator has a fixed $H^2$ domain and analytic coefficients
in $t$. The exact eigenvalue is analytic locally; the HF Hessian is
invertible on its occupied-subspace chart, so its global branch and
energy are likewise real-analytic locally in $t$. No differentiation
of a moving Coulomb singularity is required.

Write $T_a(t)$ for the physical kinetic energy of either minimizer,
with $a\in\{\mathrm{E},\mathrm{HF}\}$. The envelope identity in the
dilated variables gives
\[
 t\frac{d}{dt}\bigl[t^2E_a(t)\bigr]
 =t^2\bigl[E_a(t)-T_a(t)\bigr].
\]
Equivalently,
\[
 T_a(t)=-E_a(t)-tE_a'(t).
\]
Subtracting yields the exact identity
\[
 T_{\mathrm{HF}}(t)-T_{\mathrm E}(t)
 =-C_\lambda(t)-tC_\lambda'(t)
 =-\frac{d}{dt}\bigl[tC_\lambda(t)\bigr].
\]
The same relation follows from the molecular virial theorem. Adding
nucleus--nucleus repulsion to both energies changes neither $C_\lambda$
nor this identity, since that repulsion is proportional to $t^{-1}$.

Consequently it suffices to find $t_0<t_1$ with
\[
 t_0c_2(t_0)>t_1c_2(t_1).
\]
The order-two expansions at these two fixed endpoints imply
$t_0C_\lambda(t_0)>t_1C_\lambda(t_1)$ for every sufficiently small
positive $\lambda$. The mean value theorem then gives some
$t_*\in(t_0,t_1)$ with $T_{\mathrm{HF}}(t_*)>T_{\mathrm E}(t_*)$.
No asymptotic estimate for $c_2'$ or for the derivative of the
perturbation remainder is needed.

Finally the unitary substitution $y_i=\lambda x_i$ gives
\[
 H_\lambda(t)\simeq\lambda^2\left[
 T_y-\sum_{i,A}\frac{z_A/\lambda}{|y_i-\lambda t\rho_A|}
 +\frac1{|y_1-y_2|}\right].
\]
It preserves full HF global minimality, all symmetry properties, and
the sign of the kinetic-energy difference. Taking integer base charges
$(z_A)=(3,2,2)$ and $\lambda=1/n$ for sufficiently large integer $n$
therefore produces integer nuclear charges $(3n,2n,2n)$, with standard
electron--electron Coulomb coupling.

\section{A three-nucleus family with an arbitrarily high correlation peak}
\label{sec:clusters}

All operators below act on $L^2(\mathbb R^3)$ and use
$T=-\tfrac12\Delta$. Fix orthogonal unit vectors $e_1,e_2$ and set
\[
 v_{L,d}(x)=-\frac3{|x|}
 -\frac2{|x-d(Le_1+e_2/2)|}
 -\frac2{|x-d(Le_1-e_2/2)|},\qquad h_{L,d}=T+v_{L,d}.
\]
Thus $d$ changes all nuclear positions by a common homothety. Every
member of the family has exactly three positive integer nuclear charges.

\subsection{The isolated clusters and the crossing}

Define
\[
 h_A=T-3/|x|,\quad e_A=-9/2,\quad
 h_B(d)=T-2/|x-de_2/2|-2/|x+de_2/2|.
\]
Let $a$ and $b_d$ be their positive normalized ground orbitals and let
$e_B(d)=\inf\sigma(h_B(d))$. Positivity improvement makes each ground
eigenvalue simple. The common Coulomb form domain is $H^1$.
After a unitary coordinate dilation, $h_B(d)$ is the form-analytic family
\[
 d^{-2}T+d^{-1}\bigl(-2/|x-e_2/2|-2/|x+e_2/2|\bigr),\qquad d>0.
\]
Consequently $e_B$ is real analytic on $(0,\infty)$.
To justify the coalescence limit at the level of forms, translated Hardy
and the fundamental theorem of calculus give, for $u\in H^1$,
\[
 \left|\int\left(\frac1{|x-a|}-\frac1{|x-b|}\right)|u(x)|^2\,dx\right|
 \leq 4|a-b|\,\|\nabla u\|_2^2.
\]
Indeed the absolute difference of the two kernels is bounded, almost
everywhere, by
$|a-b|\int_0^1|x-((1-s)a+sb)|^{-2}\,ds$.
This proves convergence in form norm to $T-4/|x|$ as $d\downarrow0$,
including the singularities. At dissociation a three-piece IMS partition
about the two charge-2 centers gives
$e_B(d)\geq-2-O(d^{-1})-O(d^{-2})$; a hydrogenic trial near either
center gives $e_B(d)\leq-2$. Therefore
\[
 \lim_{d\downarrow0}e_B(d)=-8,
 \qquad \lim_{d\to\infty}e_B(d)=-2.
\]
In particular there is an upward sign-changing zero $d_0>0$ of
$e_B(d)-e_A$. Analyticity, together with nonconstancy, permits a compact
interval $I=[a_0,b_0]\subset(0,\infty)$ containing this zero only, with
\[
 e_B(a_0)<e_A<e_B(b_0).
\]
The interval can be chosen sufficiently small that, for some $\eta>0$,
both cluster ground energies belong to $(e_A-\eta,e_A+\eta)$ and all
other cluster spectra lie in $[e_A+4\eta,\infty)$. We also choose
$e_A+4\eta<0$. This follows from the isolated simple ground eigenvalues
at $d_0$, continuity of the relevant spectral projections, and the fixed
gap of $h_A$.

\subsection{Uniform two-dimensional cluster reduction}

Write $R=Ld$ and $\tau_R f(x)=f(x-Re_1)$. Smooth cutoffs centered at
$0$ and $Re_1$, supported in balls of radius $R/3$ and equal to one in
balls of radius $R/4$, give normalized, nonnegative, disjointly supported
orbitals $a_{L,d}$ and $b_{L,d}$ obtained by cutting off $a$ and
$\tau_R b_d$. Uniformly for $d\in I$,
\[
 \|a_{L,d}-a\|_{H^1}\to0,\qquad
 \|b_{L,d}-\tau_Rb_d\|_{H^1}\to0.
\]
For the translated expression in the second limit, $H^1$ is translation
invariant. Compactness of the continuous family $\{b_d:d\in I\}$ in
$H^1$ supplies the uniform tails needed here. The cutoff commutator and
the remote Coulomb potential give
\[
 \|(h_{L,d}-e_A)a_{L,d}\|_2\to0,\qquad
 \|(h_{L,d}-e_B(d))b_{L,d}\|_2\to0
\]
uniformly on $I$. In fact the remote-potential and cutoff-commutator
terms are $O(R^{-1})$ once the cutoffs are normalized.

For completeness, the corresponding lower bounds do not presume that
the two orbital ansatz is an exact model. Choose a three-term IMS
partition $\chi_A^2+\chi_B^2+\chi_\infty^2=1$ adapted to the same
balls, with derivatives $O(R^{-1})$. On the $A$ and $B$ pieces the
other cluster potential is $O(R^{-1})$; on the exterior piece all
Coulomb potentials are $O(R^{-1})$. Hence the full quadratic form is
bounded below by the direct sum of the two cluster forms and the free
exterior form, minus $O(R^{-1})\|u\|_2^2$. More explicitly, the map
\[
 Ju=(\chi_Au,\tau_R^{-1}\chi_Bu,\chi_\infty u)
\]
is an isometry into the direct-sum space, and
\[
 q_{L,d}[u]\geq
 q_{h_A\oplus h_B(d)\oplus T}[Ju]
 -\varepsilon_R\|u\|_2^2,\qquad
 \varepsilon_R=O(R^{-1})+O(R^{-2}).
\]
The isometry preserves the dimensions of trial subspaces; enlarging its
range to the full direct sum gives lower bounds in the correct direction
for every min--max level. Thus this estimate controls the continuum as
well as the discrete spectrum. The min--max principle,
together with the two cutoff trial states, gives for the first three
min--max levels
\[
 \begin{split}
 \epsilon_0(L,d)&=\min(e_A,e_B(d))+o(1),\\
 \epsilon_1(L,d)&=\max(e_A,e_B(d))+o(1),\\
 \epsilon_2(L,d)&\ge e_A+3\eta
 \end{split}
\]
uniformly for $d\in I$ and all sufficiently large $L$. The precise
constant $3\eta$ may be decreased without affecting the argument.

Let $P_{L,d}$ be the spectral projection onto the first two eigenvalues.
The preceding quasimode residuals and the uniform gap above this
two-dimensional space imply
\[
 \|(1-P_{L,d})a_{L,d}\|_2+
 \|(1-P_{L,d})b_{L,d}\|_2\to0.
\]
These convergences also hold in $H^1$. Indeed the uniform Hardy estimate
for the total charge $7$ is
\[
 q_{L,d}[u]+196\|u\|_2^2\ge\tfrac14\|\nabla u\|_2^2.
\]
For $z=(1-P)a_{L,d}$, commutation of $P$ with $h_{L,d}$ gives
\[
 q_{L,d}[z]-e_A\|z\|_2^2
 =\langle z,(h_{L,d}-e_A)a_{L,d}\rangle,
\]
so the residual bound upgrades $L^2$ convergence to $H^1$ convergence.
The same argument applies to $b_{L,d}$. Since the two trial vectors are
orthonormal and $P_{L,d}$ has rank two, every normalized vector in its
range has, uniformly, an expansion
\[
 u=\alpha a_{L,d}+\beta b_{L,d}+r,
 \qquad \|r\|_{H^1}=o(1),\qquad
 |\alpha|^2+|\beta|^2=1+o(1).
\]
This establishes the continuum reduction with an error estimate; it does
not replace the continuum Hamiltonian by a finite matrix.

\subsection{Population balance and the small denominator}

The full one-electron ground state $\phi_{0,L,d}$ is positive and simple.
Define its $A$-cluster population by
\[
 p_L(d)=\|\chi_{A,L,d}\phi_{0,L,d}\|_2^2,
\]
where the cutoff equals one in the inner $A$ ball and vanishes on the
$B$ cutoff support. The family of cutoffs and the positive ground
orbitals are continuous in $d$, so $p_L$ is continuous. For the
two-dimensional expansion above, uniformly on $I$,
$p_L(d)=|\alpha|^2+o(1)$. The endpoint energy gaps imply
\[
 p_L(a_0)\longrightarrow0,\qquad
 p_L(b_0)\longrightarrow1.
\]
For every sufficiently large $L$ there is therefore a $d_L\in I$ with
$p_L(d_L)=1/2$. The uniform two-dimensional reduction gives, at these
points, positive coefficients tending to $1/\sqrt2$ in the ground
orbital. The quasimode equations, tested against this ground orbital,
then force
\[
 \epsilon_0(L,d_L)-e_A\to0,
 \qquad \epsilon_0(L,d_L)-e_B(d_L)\to0.
\]
There is only one root in $I$, so $d_L\to d_0$. The second eigenvalue
also tends to $e_A$, while the third remains uniformly separated. Ground
state simplicity gives a strictly positive, but vanishing, gap
\[
 g_L=\epsilon_1(L,d_L)-\epsilon_0(L,d_L)>0,
 \qquad g_L\longrightarrow0.
\]
There are exactly two eigenvalues below the upper spectral gap, so the
first excited eigenvalue is simple as well. A real sign for its orbital
can be chosen such that
\[
 \begin{split}
 \phi_{0,L,d_L}&=(a_{L,d_L}+b_{L,d_L})/\sqrt2+o_{H^1}(1),\\
 \phi_{1,L,d_L}&=(a_{L,d_L}-b_{L,d_L})/\sqrt2+o_{H^1}(1).
 \end{split}
\]

Define the Coulomb bilinear form
\[
 D(f,g)=\iint\frac{f(x)g(y)}{|x-y|}\,dx\,dy.
\]
Sobolev embedding and the Hardy--Littlewood--Sobolev inequality make
$D$ continuous on $L^{6/5}\times L^{6/5}$. The preceding $H^1$
convergences therefore yield
\[
 K_L=D(\phi_{0,L,d_L}\phi_{1,L,d_L},
        \phi_{0,L,d_L}\phi_{1,L,d_L})
 \longrightarrow\frac{U_A+U_B}{4}>0,
\]
where $U_A=D(a^2,a^2)=15/8$ and
$U_B=D(b_{d_0}^2,b_{d_0}^2)>0$. The cross-cluster term tends to zero:
the cutoff supports are separated by $R/3$, so its absolute value is
at most $3/R$.

\subsection{The exact second-order coefficient}

For a fixed finite $L$ and $d$, let $\phi_0$ and $\epsilon_0$ be the
one-electron ground orbital and energy, and set
$Q=1-|\phi_0\rangle\langle\phi_0|$,
$\Phi_0=\phi_0\otimes\phi_0$, and $W=|x-y|^{-1}$.
In the two-electron spin-singlet sector, subtraction of the HF orbital
relaxation contribution from the exact second-order perturbation formula
leaves precisely
\[
 C_2(L,d)=
 \left\langle B,
 \bigl[(h-\epsilon_0)\otimes1+1\otimes(h-\epsilon_0)\bigr]^{-1}
 B\right\rangle,
 \qquad B=(Q\otimes Q)W\Phi_0.
\]
The inverse is on $Q\otimes Q$. The coefficient is nonnegative. The
single normalized double excitation $\phi_1\otimes\phi_1$ gives the
rigorous lower bound
\[
 C_2(L,d_L)\ge\frac{K_L^2}{2g_L}\longrightarrow\infty.
\]
This estimate includes the entire continuum in the reduced resolvent;
no orbital basis truncation has been made.

At the fixed endpoint $b_0$, by contrast, the one-electron ground gap
has a positive lower bound $\gamma$ independent of sufficiently large
$L$. Consequently
\[
 C_2(L,b_0)\le\frac{\|W\Phi_0\|_2^2}{2\gamma}
 \le\frac{2\|\nabla\phi_0\|_2^2}{\gamma}\le M<\infty.
\]
The second inequality is the ordinary three-dimensional Hardy inequality
in $x$, centered at $y$, and then integrated against $|\phi_0(y)|^2$.
The final gradient bound follows from the uniform Coulomb form estimate
and the bounded ground energies.

We conclude that for some fixed, finite $L$, and its finite $d_L\in I$,
\[
 d_L C_2(L,d_L)>b_0 C_2(L,b_0).
\]
This is the strict endpoint inequality required for the full-HF,
finite-coupling and molecular-virial assembly. The choices of $L$ and
$d_L$ are existential and have not been given numerical certificates.

\section{Finite parameters, integer charges, and proof of the main theorem}
\label{sec:assembly}

Let \(I=[a_0,b_0]\), \(d_L\), and \(C_2(L,d)\) be supplied by
Section~\ref{sec:clusters}. The parameters \(a_0,b_0\) are independent
of \(L\); \(0<a_0<d_L<b_0\) for large \(L\). Define
\begin{equation}
 \Delta_L=d_L C_2(L,d_L)-b_0 C_2(L,b_0).
 \label{eq:Deltadef}
\end{equation}
Along integers \(L\to\infty\),
\begin{equation}
 \Delta_L\longrightarrow+\infty.
 \label{eq:Deltainfty}
\end{equation}
Indeed, \(d_L\geq a_0>0\), the first coefficient diverges, and the
coefficient at \(b_0\) is uniformly bounded.

Fix any target \(\mathcal K>0\). Choose and now \emph{freeze} a finite
integer \(L\) so large that
\begin{equation}
 \Delta_L>4\mathcal K(b_0-a_0).
 \label{eq:Lchoice}
\end{equation}
The one-body ground state of \(h_{L,d}\) is simple for each \(d\in I\).
After dilation to fixed nuclear positions, norm-resolvent continuity and
compactness of \(I\) imply a strictly positive minimum of its ground-state
spectral gap. This minimum may be extremely small; no lower bound
uniform in \(L\) is asserted or needed.

Apply Lemma~\ref{lem:nuclear-full-hf} uniformly on this fixed interval.
For all sufficiently small positive \(\lambda\), both exact and full HF
ground states are unique, are isolated or strictly stable as appropriate,
and their energies are analytic in \(d\). In particular, with
\[
 C_\lambda(L,d)=E_{\mathrm{HF},\lambda}(L,d)-E_\lambda(L,d),
 \qquad F_\lambda(d)=d C_\lambda(L,d),
\]
Lemma~\ref{lem:nuclear-c2} at the two \emph{fixed} points \(d_L,b_0\)
gives
\begin{align}
 F_\lambda(d_L)-F_\lambda(b_0)
 &=\lambda^2\Delta_L+O_L(\lambda^3)
 \geq\frac{\lambda^2\Delta_L}{2}>0.
 \label{eq:actualendpoint}
\end{align}
The constants in this remainder may depend on the selected finite \(L\).
Only two pointwise Taylor expansions are used; their derivatives and a
uniform expansion as \(L\to\infty\) are not required.

The ordinary mean value theorem supplies a point
\(d_*=d_*(\lambda)\in(d_L,b_0)\) at which
\begin{align}
 T_{\mathrm{HF},\lambda}(L,d_*)-T_{\mathrm E,\lambda}(L,d_*)
 &=-F_\lambda'(d_*)\\
 &\geq\frac{\lambda^2\Delta_L}{2(b_0-d_L)}.
 \label{eq:weakmargin}
\end{align}
The kinetic difference is continuous in \(d\): in scaled coordinates the
exact ground state and the HF frame vary analytically in the common
form domain, and physical kinetic energy is \(d^{-2}\) times the
corresponding continuous quadratic form. Therefore a rational
\(\widehat d=\widehat d(\lambda)\in(d_L,b_0)\) can be chosen sufficiently
close to \(d_*\) that
\begin{equation}
 T_{\mathrm{HF},\lambda}(L,\widehat d)-T_{\mathrm E,\lambda}(L,\widehat d)
 >\frac{\lambda^2\Delta_L}{4(b_0-d_L)}.
 \label{eq:rationalmargin}
\end{equation}

Now take \(\lambda=M^{-1}\) for any sufficiently large integer \(M\).
The unitary dilation \(y_i=\lambda x_i\) transforms the selected weak-coupling
Hamiltonian into \(\lambda^2 H[V_{M,L,\widehat d}]\).
Both kinetic expectations in the physical Hamiltonian are multiplied
by \(\lambda^{-2}=M^2\). Hence
\begin{equation}
 T_{\mathrm{HF}}-T_{\mathrm E}
 >\frac{\Delta_L}{4(b_0-d_L)}
 \geq\frac{\Delta_L}{4(b_0-a_0)}
 >\mathcal K.
 \label{eq:physicalmargin}
\end{equation}
The unitary acts identically on both spin components and preserves
decomposability, so it carries the \emph{full global} HF minimum to the
full global HF minimum of the physical problem. Uniqueness, real
closed-shell form, and preservation of spatial symmetries are unchanged.
The exact singlet ground state remains unique. This proves
Theorem~\ref{thm:main}.

\begin{remark}[The quantifier order]
The argument chooses a finite \(L\), next fixes the two finite geometries
\(d_L,b_0\), and only then chooses a positive \(\lambda=1/M\).
No Hamiltonian with infinite separation, a degenerate one-electron ground
state, zero interaction, or infinite nuclear charge is the counterexample.
Limits prove the existence of suitable \emph{finite} parameters. The
sequence of rational geometries may depend on \(M\).
\end{remark}

\section{Interpretation and exact boundaries of the conclusion}
\label{sec:scope}

\paragraph{Why the nuclear restriction is substantive.}
The previously used general smooth-potential construction does not directly
belong to the nuclear class. Here every external potential has exactly the
form \(-\sum_A Z_A/|x-R_A|\), with \(Z_A>0\). In particular its
distributional Laplacian is the positive measure
\[
 \Delta v=4\pi\sum_A Z_A\delta_{R_A}.
\]
The current proof never approximates an arbitrary signed or oscillating
external field by nuclei; it uses only positive nuclear attractions.

\paragraph{The physical mechanism within the model.}
At small internal distance the two-charge cluster binds a one-electron
state more strongly than the single charge-3 center; at larger internal
distance it binds less strongly. A distant third center turns this crossing
of separated-cluster energies into a very narrow avoided crossing.
Near population balance, the low double excitation has a small energy
denominator and a nonzero Coulomb matrix element. Correlation can therefore
change sharply as all nuclear distances are varied. The kinetic comparison
depends on that variation, not merely on the nonnegative energy gap
\(E_{\mathrm{HF}}-E\).

\paragraph{Why the atomic result is not contradicted.}
For a one-center Coulomb system, the virial theorem gives
\(T_{\mathrm{HF}}-T_{\mathrm E}=-(E_{\mathrm{HF}}-E)\leq0\).
For several fixed nuclei the additional derivative in
\[
 T_{\mathrm{HF}}-T_{\mathrm E}=-C-dC'
\]
need not vanish. The construction forces this derivative contribution to
overcome the nonnegative gap. An equilibrium geometry of the exact energy
need not be an equilibrium geometry of the HF energy; the two stationary
conditions cannot be silently combined at one geometry.

\paragraph{What is and is not delivered.}
The result is an existence theorem for a countable three-center family
with positive integer nuclear charges. It includes all virtual bound and
continuum excitations, full general-spinor HF minimization, and a nonzero
kinetic margin. It does not supply a practical value of \(M\), a lower bound
on the relative size of the effect, a stable nuclear configuration, or a
counterexample with nuclear charges restricted to known elements.
For potentially enormous \(M\), the chosen nonrelativistic mathematical
model is not a quantitatively realistic description of a laboratory ion.

\paragraph{Numerical sign changes are not substituted for a proof.}
Finite basis calculations can produce negative kinetic correlation
corrections even for atoms, where the complete-space sign is fixed by
the virial theorem. This failure mode is documented in \cite{RC}.
No such numerical sign is used here. A numerical parameter certificate
would be a distinct deliverable from the analytical existence proof.

\paragraph{Related cases.}
The companion materials separate other statements from the theorem proved
here. An extension replaces the three integer charges with distinct unit
charges clustered near the three original locations. A separate continuum
note treats ordinary \(\mathrm H_2\) at large separation: its global
spinor Hartree--Fock minimizers break spin symmetry, so that note does not
give a symmetry-preserving hydrogen counterexample. The finite-basis
He/H and Li/He calculations are numerical candidates, not certified
continuum counterexamples. See the
\href{https://github.com/HandsomeSteven666/hartree-fock-kinetic-energy-counterexample}{companion repository}.

\appendix
\section{Adversarial checks and their resolutions}
\label{sec:audit}

This appendix records the mathematical attacks applied during internal
review. It is not an external referee report or a machine verification of
the theorem. Each item identifies the actual argument supporting the
claimed conclusion.

\subsection{Does the construction really remain a positive nuclear potential?}
Yes. The three charges in the auxiliary family are exactly \(3,2,2\).
The final dilation produces \(3M,2M,2M\), each a positive integer.
All nuclear distances are finite and nonzero. No smooth-potential
approximation, negative nucleus, charge distribution, or extra term is
introduced. The unit electron--electron coefficient is recovered explicitly.

\subsection{Are infinite separation and zero interaction being used as a counterexample?}
No. The large-\(L\) limit establishes a strict inequality between two
coefficients. A finite \(L\) satisfying that inequality is then fixed.
Only afterwards is a small \emph{positive} coupling selected. No uniform
positive coupling threshold as \(L\to\infty\) is required. At the final
parameters the one-electron gap is strictly positive and all states used
are normalizable bound states.

\subsection{Is the full continuum being replaced by a two-site model?}
No. The IMS isometry gives a lower bound for the full quadratic form.
Min--max bounds give exactly two low levels and a uniform gap above
them. Quasimode residuals control the actual spectral projection.
The Coulomb coefficient is defined using the full double-excitation
resolvent, including continuous spectrum. A single channel supplies
a lower bound for that full positive quadratic form.

\subsection{Could the small denominator be canceled by a small numerator?}
The numerator is controlled independently. Exact population balance and
positivity give the symmetric ground combination in the cluster limit.
Orthogonality gives the opposite signs in the first excited orbital.
Strong \(H^1\) approximation, Sobolev embedding, and HLS imply
\[
 D(\phi_0\phi_1,\phi_0\phi_1)\longrightarrow
 \frac{D(a^2,a^2)+D(b_{d_0}^2,b_{d_0}^2)}4>0.
\]
The zero integral of \(\phi_0\phi_1\) does not force its Coulomb quadratic
form to vanish. The two self terms remain positive, while the cross
term tends to zero.

\subsection{Is \(H^1\) convergence being assumed from \(L^2\) convergence?}
No. Let \(P\) be the actual low spectral projection and \(z=(1-P)a_{L,d}\).
Commutation gives
\[
 q[z]-e_A\|z\|_2^2
 =\langle z,(h-e_A)a_{L,d}\rangle.
\]
The spectral gap controls \(\|z\|_2\) by the quasimode residual. The
uniform total-charge-seven estimate
\[
 q[z]+196\|z\|_2^2\geq\frac14\|\nabla z\|_2^2
\]
then controls the gradient. Both projected trial vectors converge in
\(H^1\), and their Gram matrix tends to the identity.

\subsection{Is the cluster crossing assumed to be monotone or linear?}
Neither is required. The diatomic energy has limits \(-8\) and \(-2\),
straddling the atomic value \(-9/2\). Analyticity gives an isolated
upward sign-changing root. Its derivative can vanish. Population
balance and the endpoint argument do not require a nonzero slope,
an exact tunneling exponent, or global monotonicity.

\subsection{Does a stable restricted HF solution replace a full global minimum?}
No. All complex general-spinor projectors with energy below the
closed-shell trial energy obey the same spectral localization bound.
They all lie inside a single graph ball, where the full functional is
strictly convex for sufficiently small coupling. The constructed
stationary point is therefore the unique \emph{global} minimum over all
Slater determinants. Spin-rotation invariance is invoked only after
global uniqueness, and then forces the closed-shell form.

\subsection{Is existence being smuggled in through compactness of an atomic resolvent?}
No compact one-body resolvent is assumed. The stationary point is
constructed by the analytic implicit-function theorem in a Hilbert graph
space. Strict convexity and the global trial-energy trapping prove
existence and uniqueness directly. The uniform-family alternative uses
weak compactness of a Hilbert ball and convexity of the chart functional,
not compact embedding of physical space.

\subsection{Does the second-order coefficient omit orbital relaxation or spin factors?}
The HF orbital derivative is \(u=-Rb\). Its quadratic energy correction
is \(-2\langle b,Rb\rangle\). In the exact expansion the two orthogonal
single-excitation components give precisely the same contribution.
Their subtraction leaves the double sector. The normalized double
\(\phi_1\otimes\phi_1\) has denominator \(2(\epsilon_1-\epsilon_0)\).
This factor and the atomic Coulomb integral \(15/8\) were also checked
by exact algebra.

\subsection{Are the parameter derivatives legitimate at nuclear singularities?}
All derivatives are taken after the coordinate dilation \(x=dy\), which
fixes the nuclear positions. The operator family has fixed domain
\(H^2\) and the form domain is \(H^1\). The exact branch is isolated
uniformly on the chosen finite interval: \(W\geq0\) bounds the next
spectral level from below, and the product trial state bounds the
ground energy from above. The HF Hessian is uniformly positive there.
Analyticity is asserted only for this analytic parameter family.

\subsection{Is an uncontrolled perturbation remainder being differentiated?}
No. The expansion is used only at two fixed points after \(L\) is
selected. It establishes a strict decrease of the \emph{actual} function
\(dC_\lambda(d)\). The mean value theorem is then applied to that
analytic actual function. No estimate for a derivative of the
perturbation remainder enters the proof.

\subsection{Could either scaling or the virial identity reverse the sign?}
Both scalings have been derived from the kinetic and Coulomb homogeneities.
The homothetic identity is
\[
 T_{\mathrm{HF}}-T_{\mathrm E}=-(dC_\lambda)'.
\]
The final physical Hamiltonian satisfies
\[
 U_\lambda H_\lambda U_\lambda^{-1}
 =\lambda^2 H_{\mathrm{phys}},\qquad
 (U_\lambda\Psi)(y_1,y_2)=\lambda^{-3}
 \Psi(y_1/\lambda,y_2/\lambda).
\]
Thus the physical kinetic difference is \(\lambda^{-2}\) times the
auxiliary difference. Nuclear repulsion cancels in \(C_\lambda\).

\subsection{What remains outside this manuscript?}
The proof supplies existence and an explicit countable potential family,
not a numerical certificate for one parameter tuple. It does not bound
charges by the periodic table, impose charge neutrality, minimize over
nuclear positions, or add relativistic physics. The internal review
found no unresolved core lemma after the stated precision repairs; this
is not a claim that external review can no longer reveal an error.

\section{Exact algebra checks}
\label{sec:checks}
The accompanying Python script uses exact arithmetic and symbolic
integration to check the normalization factors, signs, and constants
listed below. These checks are intentionally limited: they do not
prove spectral convergence, infinite-dimensional global optimality,
or the existence of a numerically specified counterexample.
\begin{enumerate}
\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\item \textbf{Homothetic virial sign.} PASS. The fixed-coordinate envelope identity gives T = -E - d E prime.
\item \textbf{Correlation derivative sign.} PASS. Subtracting the exact identity from the HF identity gives -C - d C prime.
\item \textbf{HF orbital relaxation.} PASS. The minimized quadratic form is minus twice the reduced-resolvent singles form.
\item \textbf{Exact singles cancellation.} PASS. The two orthogonal exact singles have the same total coefficient as HF relaxation.
\item \textbf{Separated-cluster transition integral.} PASS. The limiting transition Coulomb integral is one quarter of the two self terms.
\item \textbf{Hydrogenic Coulomb self integral.} PASS. Exact radial integration gives 5 Z / 8, hence 15 / 8 for the charge-3 center.
\item \textbf{Charge-seven form coercivity.} PASS. The Hardy form bound has the stated constant 196 and gradient coefficient one quarter.
\item \textbf{Cluster-energy ordering.} PASS. The united and dissociated diatomic energies straddle the charge-3 atomic energy.
\item \textbf{Unit coupling and integer charges.} PASS. For lambda = 1 / M, the final nuclear charges are 3 M, 2 M, 2 M and the interaction coefficient is one.
\item \textbf{Physical kinetic margin.} PASS. The final dilation cancels the lambda squared factor in the weak-coupling lower bound.
\end{enumerate}
\noindent\textbf{Result:} 10 exact checks passed.

\end{document}